\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Goldbach representation counts on a fixed Bose--Chowla difference table and simultaneous shifts on graphs},
 pdfsubject={Analytic number theory and probabilistic combinatorics},
 pdfauthor={Changlong Du, Zhe Lu, Yu Peng},
 pdfkeywords={Goldbach problem, Bose--Chowla sets, difference tables, circle method, Lov\'asz local lemma}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]

\title[Goldbach shifts on a fixed difference table]{Goldbach representation counts on a fixed Bose--Chowla difference table and simultaneous shifts on graphs}
\author{Changlong Du}
\author{Zhe Lu}
\author{Yu Peng}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\ifXeTeX\renewcommand{\setminus}{\mathbin{\backslash}}\fi
\begin{abstract}
At a large dyadic scale $X$ we fix one table of about $(\log X)^{10}$
integers. For each even $N\in[X,2X]$, the proportion of ordered pairs
$(u,v)$ in the table for which $N+2(u-v)$ has fewer than
$10^{-4}X/(\log X)^2$ ordered representations by two primes is
$O((\log X)^{-12/5}/(\log\log X)^2)$. We group near zeros by primitive
character before removing large exceptional energies. A red--blue
separation of endpoints then bounds a high moment on the minor arcs.
The estimate gives a simultaneous assignment of vertex potentials
on finite directed graphs, even after an arbitrary half of the table
is removed at each vertex. The threshold for $X$ is ineffective.
The estimate permits failure at the original, unshifted target.
\end{abstract}
\maketitle
\markboth{C. Du, Z. Lu, and Y. Peng}{Goldbach shifts on a fixed difference table}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{One table for all edge labels}

Let $X=2^k$, with $k$ a sufficiently large integer. Write
\[
 L=\log X,\quad \ell=\log L,\quad
 s=\left\lfloor\frac{L}{10\ell}\right\rfloor,\quad
 h=\left\lfloor\frac{k-6}{s}\right\rfloor,\quad
 q=2^h,\quad M=q^s-1.
\]
All logarithms are natural. Use the characteristic-two table convention
of \cite[lines 87--103]{OneShift}, with these parameters. Realize the
base field with the first monic irreducible polynomial of degree $h$
over $\mathbb F_2$ in lexicographic coefficient order. Use the induced
coefficient order on $\mathbb F_q$ and the first monic primitive
polynomial of degree $s$ over it. Denote its distinguished root by
$\theta$. Define the table of integer representatives by
\[
 D=\{d_a:a\in\mathbb F_q\},\qquad
 1\le d_a\le M,\qquad \theta^{d_a}=\theta+a .
\]
Here $s\ge2$, so the right side never vanishes. All $q$ entries are
distinct. Only the field generation and primitivity properties matter
in the proof. There is no subsequent affine change of the table.
Since $h\log 2=10\ell+O(1)$,
\begin{equation}\label{eq:size}
 q\asymp L^{10},\qquad
 \frac{X}{64\cdot 2^s}-1\le M< X/64,\qquad M=X^{1-o(1)} .
\end{equation}
Write $r(n)$ for the number of ordered prime pairs $(p_1,p_2)$
with $p_1+p_2=n$, allowing equality of the primes.

\begin{theorem}[Difference table]\label{thm:table}
For each even $N\in[X,2X]$, let
\[
 Z_N=\#\{(u,v)\in D^2:r(N+2(u-v))<10^{-4}X/L^2\}.
\]
Uniformly in these labels,
\begin{equation}\label{eq:target}
 \frac{Z_N}{q^2}\ll L^{-7/2+o(1)}
       +L^{-12/5}\ell^{-2}+L^{-10}\ll L^{-12/5}\ell^{-2}.
\end{equation}
\end{theorem}

\begin{corollary}[Simultaneous shifts]\label{cor:graph}
Let a finite loopless directed multigraph have maximum total degree
$\Delta\le L^2/\ell^5$, counting incoming and outgoing edges with
multiplicity. Assign each edge $e$ an even label $N_e\in[X,2X]$ and
each vertex $x$ a subset $D_x\subseteq D$ of size at least $q/2$.
There exist $t_x\in D_x$ such that for every $e=(x,y)$,
\[
 t_x\ne t_y,\qquad
 r\bigl(N_e+2(t_x-t_y)\bigr)\ge 10^{-4}X/L^2 .
\]
The threshold for $k$ is independent of the graph size.
\end{corollary}

\subsection{Precedents and scope}
The table construction comes from Bose and Chowla \cite{BC}.
The manuscript \cite[lines 111--124]{OneShift} treats the union of
one-ended blocks $2^{k-1}+2d_a$ with different parameters. Its
unconditional theorem bounds the global proportion of exceptions up
to $X$ by $O_\delta(\ell^4/L^2)$, with a counting exponent depending
on $\delta$. Its single-set moment and residue estimates inform this
argument. Another manuscript \cite[Theorem 1]{PolyShift} treats
polynomial shifts at a fixed target under Dirichlet GRH. For the
classical exceptional-set setting see \cite{MV}.

The result studied here, from the proof record \cite{S150}, has two
quantifiers worth separating. The table precedes the choice of any
labels. The exceptional sets inside $D^2$ may depend on the individual
label. We retain a lower bound for the number of representations and
use the two endpoints to impose consistency at shared vertices.
The analytic estimates below use the classical Siegel theorem, so the
effective threshold claimed for the one-ended sequence does not
transfer.

\section{Divisibility of a shifted target}

Put $P=X^{0.32}$, $B_0=6000$, and $e(t)=\exp(2\pi i t)$.
In this section $u,v$ are independent and uniform on $D$. Fix $N$
as in Theorem~\ref{thm:table} and write $n=N+2(u-v)$. Then $n$ is even
and $31X/32\le n\le65X/32$.

\begin{lemma}\label{lem:table}
Equal sums modulo $M$ of two lists of the same length $a\le s$ from
$D$ determine the same multiset, with repetitions. For $1\le d\le P$,
\begin{equation}\label{eq:div}
 \Pr(d\mid n)\le 2/d+O(L^{-6}\ell^{-2}).
\end{equation}
For each $L^{2B_0}<f\le P$,
\begin{equation}\label{eq:danger}
 \Pr\bigl(f/(f,n)\le L^{B_0}\bigr)\ll L^{-6+o(1)}.
\end{equation}
We call this last event a dangerous conductor for $n$.
\end{lemma}

\begin{proof}
The two monic products of linear factors $T+b$ from the two lists
agree at $\theta$. Their difference has degree at most $a-1<s$.
It vanishes identically, giving the multiset assertion.

For $1\le r<M$, assign $\theta$ the character value $e(r/M)$.
Katz's estimate \cite[Theorem 1]{Katz} for this nontrivial
multiplicative character on the translate $\theta+\mathbb F_q$ gives
\[
 \left|\sum_{t\in D} e(rt/M)\right|\le(s-1)\sqrt q.
\]
For $0<b<d$, expand $e(bt/d)$ on $1,\ldots,M$ in frequencies $r/M$.
The coefficients have moduli at most
$\min(1,(2M\|b/d-r/M\|)^{-1})$, with value $1$ allowed at zero
distance. Here $\|z\|$ denotes distance to the nearest integer.
Ordering the distances gives total absolute value $O(\log(2M))$,
and the coefficient at $r=0$ is $O(d/M)$. Thus
\[
 q^{-1}\left|\sum_{t\in D}e(bt/d)\right|
 \ll d/M+s\log(2M)/\sqrt q\ll L^{-3}/\ell.
\]
Reduce the divisibility condition modulo $d/(d,2)$. In the additive
character expansion all nonconstant frequencies contribute squared
moduli of the normalized sums. The constant term is $(d,2)/d$,
giving \eqref{eq:div}.

If a prime $p>L^{B_0}$ divides $f$, choose one such $p$ before
sampling. Danger forces $p\mid n$. Otherwise multiply the prime
factors of $f$ with multiplicity until the product $g$ first exceeds
$L^{2B_0}$. Then $g\le L^{3B_0}$ and $g/(g,n)$ divides $f/(f,n)$.
Danger forces $(g,n)>L^{B_0}$. Apply \eqref{eq:div} to the at most
$\tau(g)=L^{o(1)}$ eligible divisors of $g$, using the usual divisor
bound. This proves \eqref{eq:danger}.
\end{proof}

\section{A uniform expansion on the major arcs}
Choose $w\in C_c^\infty((1/10,3/2))$, $0\le w\le1$, equal to $1$ on
$[1/4,5/4]$. Define
\[
 S(\alpha)=\sum_p(\log p)w(p/X)e(p\alpha),\quad
 G_\beta(z)=\int_0^\infty w(y)e(X\beta y)y^{z-1}\,dy,\quad
 V(\beta)=XG_\beta(1).
\]
Parseval and the Chebyshev bound give
$\int_{\mathbb T}|S|^2\ll XL$, where $\mathbb T=\mathbb R/\mathbb Z$.
Use the disjoint arcs $\alpha=a/d+\beta$ with $d\le P$, $(a,d)=1$,
$|\beta|\le P/(dX)$. Disjointness follows from $2P^2<X$. Write
$\mathfrak M$ for their union and $\mathfrak m$ for its complement.

\begin{lemma}[Common height]\label{lem:explicit}
For a primitive character $\chi$ of conductor $f\mid d$, including
$f=1$, put $H_f=X^{0.321}/f$ and let $\mathcal Z_\chi$ be the multiset
of nontrivial zeros with $|\Im\rho|\le H_f$. For a submultiset $A$
write $W_\chi(\beta,A)=\sum_{\rho\in A}X^\rho G_\beta(\rho)$. Uniformly
on the indicated arcs,
\begin{align}
 \sum_p (\log p)w(p/X)\chi(p)e(p\beta)
  &= {\bf 1}_{f=1} V(\beta)-W_\chi(\beta,\mathcal Z_\chi)
      +O_w(X^{1/2}L^2),\label{eq:explicit}\\
 \int_{\mathbb R}|W_\chi(\beta,A)|^2\,d\beta
  &\ll_w XL\sum_{\rho\in A} X^{-2(1-\Re\rho)}.\label{eq:gram}
\end{align}
\end{lemma}

\begin{proof}
Use Mellin inversion on the von Mangoldt sum. Move the line of
integration of $-(L'/L)(z,\chi)X^zG_\beta(z)$ from real part $2$ to
$-1/2$. We use \cite[Section 4.1]{Helfgott} for the contour method and
\cite{IK} for the classical zero-counting and logarithmic-derivative
estimates. The pole at $1$ contributes only for $f=1$. A residue at
zero costs $O_w(1)$. The shift can be taken along horizontal lines
avoiding the zeros by an inverse logarithmic distance, using the
$O(\log(2f(2+|t|)))$ local zero count per unit height.

For every lift of this character, $X|\beta|\le H_f X^{-0.001}$.
Above $H_f$ the phase $2\pi X\beta y+t\log y$ has derivative of
magnitude $\gg_w |t|$ on the support. Repeated integration by parts
gives $G_\beta(\sigma+it)\ll_{w,A'}|t|^{-A'}$ on $-1/2\le\sigma\le2$.
Since $H_f\ge X^{0.001}$, $A'=4000$ suffices to discard the high tail.
The functional equation on the left line gives a cost
$O_w(X^{-1/2}H_fL)$ below that height. Removing prime powers costs
$O_w(X^{1/2}L^2)$. These bounds prove \eqref{eq:explicit}.

Plancherel gives the left side of \eqref{eq:gram} as
\[
 X^{-1}\int_0^\infty w(y)^2
        \left|\sum_{\rho\in A}X^\rho y^{\rho-1}\right|^2\,dy.
\]
Two integrations by parts in $\log y$ bound the Gram entries by
$O_w((1+|\Im\rho-\Im\rho'|)^{-2})$ after extracting the $X$ powers.
Each row has sum of absolute values $O_w(L)$ by the local count,
including multiplicities. For a single zero the same integral is
$O_w(X^{2\Re\rho-1})$ with no logarithmic loss.
\end{proof}

\begin{lemma}[Separation of zeros]\label{lem:density}
Let $\mathcal Z_\chi^+$ consist of zeros in $\mathcal Z_\chi$ with
$\Re\rho>1-500\ell/L$, and let $\mathcal Z_\chi^-$ be the rest.
Count primitive characters with $f\le P$ once each. Then
\begin{equation}\label{eq:density}
 \sum_\chi\#\mathcal Z_\chi^+\ll L^{977},\qquad
 \sum_\chi\sum_{\rho\in\mathcal Z_\chi^-}
       X^{-2(1-\Re\rho)}\ll L^{-23}.
\end{equation}
Every nonempty $\mathcal Z_\chi^+$ has $f>L^{2B_0}$ once $k$ is
sufficiently large.
\end{lemma}
\begin{proof}
For $1/2\le\sigma\le1$ and $T\ge2$ use Montgomery's density bound
in the form \cite[Lemma 1]{Inoue} for primitive conductors up to $Q$,
\[
 \sum_{f\le Q}\sum_{\chi\bmod f}^{*}N(\sigma,T,\chi)
 \ll (Q^2T)^{3(1-\sigma)/(2-\sigma)}(\log(QT))^{13}.
\]
Here $N(\sigma,T,\chi)$ counts zeros with real part at least $\sigma$
and absolute ordinate at most $T$. For $F\le f<2F$ take $Q=2F$,
$T=X^{0.321}/F$. Then $Q^2T\le4X^{0.641}$. The sum over the blocks
is at most a constant times $L^{14}X^{1.923(1-\sigma)}$.
The near count costs $L^{14+1.923\cdot500}=L^{975.5}$.
For the far range above $1/2+1/L$, separate strips
$i=\lfloor L(1-\Re\rho)\rfloor$. The weighted sum is
\[
 \ll L^{14}\sum_{i\ge500\ell-1}\exp(-2i+1.923(i+1))
 \ll L^{-24.5}.
\]
For lower real parts the total count $O(X^{0.641}L^2)$ suffices,
as each weight is $O(1/X)$.

For $3\le f\le L^{2B_0}$ and $|t|\ge10$, the zero-free region of
\cite[Theorem 1.1]{Khale} has width at least a constant times
$(\log(2f)+L^{2/3}\ell^{1/3})^{-1}$ at the relevant heights.
At bounded heights apply the classical zero-free region and
Siegel's theorem \cite{IK}. A possible exceptional real zero satisfies
$1-\beta\gg_\varepsilon f^{-\varepsilon}$, and
$\varepsilon=1/(4B_0)$ suffices. Each width eventually exceeds
$500\ell/L$. The conductor-one case uses the zeta zero-free region.
There is no primitive conductor-two character. The use of Siegel's
theorem here accounts for the ineffectivity.
\end{proof}

\section{Removing dangerous energy before expanding the square}
For $f\mid d$ let $\chi_d$ denote the lift of $\chi$ and set
\[
 T_d(\chi)=\sum_{b\bmod d}^{*}\overline{\chi_d(b)}e(b/d).
\]
A star on residues denotes units and a star on characters denotes
primitive characters. Inclusion--exclusion at $d/f$ gives
\[
 T_d(\chi)=\mu(d/f)\overline{\chi(d/f)}T_f(\chi),\qquad
 |T_d(\chi)|\le\sqrt f.
\]
Indeed, after imposing coprimality by a divisor of $d/f$, the sum
over lifts of a residue modulo $f$ vanishes unless the remaining
modulus equals $f$. All primes on the support exceed $d$.
The character expansion on the units has coefficient square sum $1$
and coefficient absolute sum at most $\sqrt d$. Hence on $\mathfrak M$
\begin{align}
 S&=S_0+Z^++Z^-+\mathcal E,\qquad
 S_0=\mu(d)V(\beta)/\varphi(d),\label{eq:decomp}\\
 Z^\pm&=-\sum_{f\mid d}\sum_{\chi\bmod f}^{*}
 \frac{T_d(\chi)}{\varphi(d)}\chi_d(a)
 W_\chi(\beta,\mathcal Z_\chi^\pm),\qquad
 |\mathcal E|\ll\sqrt{dX}L^2.\notag
\end{align}

\begin{proposition}\label{prop:energy}
Except on a proportion $\ll L^{-7/2+o(1)}$ of $D^2$ for the fixed $N$,
\begin{equation}\label{eq:replace}
 \int_{\mathfrak M}S^2e(-n\alpha)\,d\alpha
  =\int_{\mathfrak M}S_0^2e(-n\alpha)\,d\alpha+o(X)
\end{equation}
uniformly. These are ordinary complex squares.
\end{proposition}

\begin{proof}
Use $\|\cdot\|_2$ on $\mathfrak M$. Summing the arc lengths gives
$\|\mathcal E\|_2^2\ll P^3L^4\ll XL^{-20}$. The other small term
satisfies
\[
 \|Z^-\|_2^2
 \le\sum_\chi\sum_{\substack{d\le P\\ f\mid d}}
   \frac{f}{\varphi(d)}
    \int_{\mathbb R}|W_\chi(\beta,\mathcal Z_\chi^-)|^2\,d\beta
 \ll XL^{-20}.
\]
Here the $\beta$ intervals for all reduced numerators are identical
at fixed $d$, and distinct primitive characters have distinct lifts.
We applied orthogonality before enlarging the integration intervals,
then used \eqref{eq:gram}, \eqref{eq:density} and
$\sum_{d\le P,\,f\mid d} f/\varphi(d)\ll L\log(2L)$.
By Plancherel and $\sum_{d\le P}1/\varphi(d)\ll L$,
$\|S_0\|_2^2\ll XL$. Thus \eqref{eq:decomp} and the full-circle bound
on $S$ give $\|Z^+\|_2^2\ll XL$. Orthogonality now yields
\begin{align}
 \|Z^+\|_2^2&=\sum_\chi A_\chi,\label{eq:energy}\\
 A_\chi&=\sum_{\substack{d\le P\\f\mid d}}
    \frac{|T_d(\chi)|^2}{\varphi(d)}
     \int_{|\beta|\le P/(dX)}
        |W_\chi(\beta,\mathcal Z_\chi^+)|^2\,d\beta.\notag
\end{align}
Each $A_\chi$ is nonnegative and independent of $n$. All near zeros of
one primitive character remain inside the same absolute square.

For a given $n$, split $Z^+=Z_b(n)+Z_g(n)$ according to whether the
conductor is dangerous or safe. The split is independent of the
numerator. By \eqref{eq:danger} and Lemma~\ref{lem:density},
\[
 \mathbb E_{u,v}\|Z_b(n)\|_2^2
   =\sum_\chi A_\chi\Pr\bigl(f/(f,n)\le L^{B_0}\bigr)
   \ll XL^{-5+o(1)}.
\]
The zero terms $A_\chi=0$ may be omitted. Markov's inequality leaves
$\|Z_b(n)\|_2^2\le XL^{-3/2}$ outside the asserted exceptional
proportion. On retained pairs, replacing $S^2$ by
$(S_0+Z_g(n))^2$ costs $O(XL^{-1/4})$ by Cauchy--Schwarz.

To remove the safe terms, write $d_n=d/(d,n)$. For any character
$\psi$ modulo $d$,
\begin{equation}\label{eq:gauss}
 \frac1{\varphi(d)}
 \left|\sum_{a\bmod d}^{*}\psi(a)e(-na/d)\right|
 \le\frac{\sqrt{d_n}}{\varphi(d_n)} .
\end{equation}
If $\psi$ is nontrivial on the kernel of reduction of the units
modulo $d_n$, summing over this kernel gives zero. Otherwise the
sum reduces to a Gauss sum for a unit additive numerator modulo
$d_n$, multiplied by $\varphi(d)/\varphi(d_n)$.
A safe conductor $f\mid d$ forces $d_n>L^{B_0}$ since $f/(f,n)$
divides $d_n$.

Now expand the difference $(S_0+Z_g(n))^2-S_0^2$ by individual
zeros, regarding the principal main term as one entry. For entries
with conductors $f_1,f_2$, put $F=\operatorname{lcm}(f_1,f_2)$.
A single $\beta$ integral of a product costs $O(X)$ by the singleton
estimate after \eqref{eq:gram} and Cauchy--Schwarz. Sum the numerator
phases before taking absolute values. By \eqref{eq:gauss} the cost
for the two entries is at most a constant times
\[
 X\sum_{\substack{d\le P,\,F\mid d\\d_n>L^{B_0}}}
 \frac{\sqrt{f_1f_2}}{\varphi(d)}
 \frac{\sqrt{d_n}}{\varphi(d_n)}
 \ll X L^{1-B_0/2}(\log(2L))^2.
\]
We used $\sqrt{f_1f_2}\le F$, $d/\varphi(d)\ll\log(2L)$ and
$\sum_{d\le P,\,F\mid d}F/d\ll L$. There are $O(L^{1954})$ pairs
of entries. Since $1954+1-3000=-1045$, their combined contribution
is $o(X)$. This proves \eqref{eq:replace}.
\end{proof}

\section{From a missing representation count to a signed minor arc}
For the retained pairs, Proposition~\ref{prop:energy} gives
\begin{align}
 \int_{\mathfrak M}S^2e(-n\alpha)\,d\alpha
    &=X\mathfrak S(n)(w*w)(n/X)+o(X),\label{eq:main}\\
 \mathfrak S(n)&=2\prod_{p>2}\left(1-\frac{1}{(p-1)^2}\right)
                   \prod_{\substack{p\mid n\\p>2}}\frac{p-1}{p-2}.
 \notag
\end{align}
Indeed the coefficient for denominator $d$ is
$\mu^2(d)c_d(n)/\varphi(d)^2$ times the integral of
$V(\beta)^2e(-n\beta)$ over $|\beta|\le P/(dX)$, with $c_d$ the
Ramanujan sum. The bound $|c_d(n)|\le(d,n)$ and
$(d,n)=\sum_{a\mid(d,n)}\varphi(a)$ give
\[
 \sum_{D'\le d<2D'}\frac{(d,n)}{\varphi(d)^2}
  \ll \tau(n)\log^2(2D')/D'.
\]
The decay of $V$ bounds a single integral extension by $O(X(d/P)^2)$.
Summing dyadically and appending the tail $d>P$ costs
$O(X^{1+o(1)}/P)$. Fourier inversion and the Euler product give
\eqref{eq:main}.

For even $n$ we have $\mathfrak S(n)\ge1$ by comparison with
$\prod_{a\ge2}(1-a^{-2})=1/2$. The overlap between $[1/4,5/4]$
and its reflection about $n/(2X)$ has length at least $15/32$.
A failing pair contributes at most
$r(n)\log^2(3X/2)\le (10^{-4}+o(1))X$ on the full circle.
Consequently each retained failing pair satisfies
\begin{equation}\label{eq:negative}
 \Re\int_{\mathfrak m}S(\alpha)^2e(-n\alpha)\,d\alpha
      \le -0.4X .
\end{equation}
This common sign will permit summation over any subset of these pairs.

\begin{lemma}\label{lem:minor}
For an absolute constant $C_0$ and the fixed weight $w$,
$\sup_{\mathfrak m}|S|\ll X^{0.84}L^{C_0}$.
\end{lemma}
\begin{proof}
We give the exponent check for Vaughan's method \cite{Vaughan}.
Dirichlet approximation with $D_0=\lceil X/P\rceil$ gives a reduced
$a/d$ with $|\alpha-a/d|\le1/(dD_0)$ and $P<d\le D_0\le2X^{0.68}$.
On any interval of at most $d/2$ consecutive integers, the points
$r\alpha\bmod1$ have mutual spacing at least $1/(2d)$.
For any interval of $J$ integers we obtain
\[
 \sum_r \min(H,\|r\alpha\|^{-1})
 \ll(1+J/d)(H+d\log(2d)).
\]
For $1\le r\le d/2$ the spacing from zero gives $O(d\log(2d))$.

Replace the prime weight by $\Lambda$ at cost $O(\sqrt X L^2)$.
For $U_0=X^{0.4}$ the convolution identity is
\[
 \Lambda=\Lambda_{\le U_0}+\mu_{\le U_0}*\log
        -\mu_{\le U_0}*\Lambda_{\le U_0}*1
        +\mu_{>U_0}*(\Lambda_{>U_0}*1).
\]
The first term misses the support. In the two middle terms the
outer variable $r\le U_0^2$ has coefficient bounded by $1+\log r$.
Partial summation in the second variable gives
$O(L\min(X/r,\|r\alpha\|^{-1}))$.
Apply the improved spacing bound for $r\le d/2$ and split the
remaining $r$ dyadically. Up to fixed powers of $L$, this costs
$X/d+U_0^2+d\ll X^{0.8}$.

For the last term take boxes $a'\asymp H$, $b'\asymp J$ with
$HJ\asymp X$ and $X^{0.4}\ll H,J\ll X^{0.6}$. The coefficients are
$O(L)$. Use Cauchy--Schwarz in $a'$, expand in $b'_1,b'_2$ and apply
the spacing bound to the nonzero differences. The product of smooth
weights has bounded variation in $a'$.
Up to fixed powers of $L$ the squared box sum is bounded by
\begin{align*}
 H\{HJ+J(1+J/d)(H+d\log(2d))\}
  &\ll (HX+JX+X^2/d+Xd)\log(2d)\\
  &\ll X^{1.68}L .
\end{align*}
Summing the boxes proves the claim.
\end{proof}

\section{The two endpoint lists}
\begin{proof}[Proof of Theorem~\ref{thm:table}]
For fixed $N$, discard the exceptional pairs of
Proposition~\ref{prop:energy} and set aside the diagonal.
Color each table entry red or blue independently with equal
probabilities. Some coloring retains at least a quarter of the
remaining failing pairs as red-to-blue pairs. Call this family
$\mathcal F$, put $m=|\mathcal F|$, and assume $m>0$.
For $j=\lfloor s/2\rfloor$ define
\[
 U(\alpha)=\sum_{(u,v)\in\mathcal F}e(-2(u-v)\alpha).
\]
Then
\begin{equation}\label{eq:moment}
 \int_{\mathbb T}|U|^{2j}\,d\alpha\le (j!)^2 m^j.
\end{equation}
Indeed a contributing tuple has
$\sum_i u_i+\sum_i v'_i=\sum_i u'_i+\sum_i v_i$.
Both sides have $2j\le s$ terms. By Lemma~\ref{lem:table}
the multisets agree. Distinct colors separate the two endpoint
multisets. Given the first $j$ ordered pairs, at most $j!$ orders are
possible for each list on the other side. Repetitions only decrease
this count.

Summing \eqref{eq:negative} over $\mathcal F$ and applying H\"older's
inequality with $|e(-N\alpha)|=1$ gives
\begin{align*}
 0.4Xm&\le\int_{\mathfrak m}|S|^2|U|\,d\alpha\\
 &\le \|U\|_{2j}
   (\sup_{\mathfrak m}|S|)^{1/j}
   \left(\int_{\mathbb T}|S|^2\right)^{1-1/(2j)}\\
 &\ll j\sqrt m\,(X^{0.84}L^{C_0})^{1/j}
                    (XL)^{1-1/(2j)} .
\end{align*}
The constants are uniform in $j$ since $(j!)^{1/j}\le j$. Hence
\[
 m\ll j^2 L^{2+(2C_0-1)/j}X^{0.68/j}
       \ll L^{17.6}\ell^{-2}.
\]
Indeed $j=L/(20\ell)+O(1)$ and $0.68 L/j=13.6\ell+O(\ell^2/L)$.
Restoring all classes of pairs gives
\[
 Z_N/q^2\ll L^{-7/2+o(1)}+4m/q^2+1/q,
\]
which is \eqref{eq:target} by \eqref{eq:size}. The case $m=0$
uses the same estimate without its middle term.
\end{proof}

\begin{example}
For $j=2$ let all four pairs between two red elements $a,b$ and two
blue elements $c,d$ be present. The tuple $((a,c),(b,d))$ can match
$((a,d),(b,c))$. This is why the two lists may permute separately.
Each color has two repeated tuples with one ordering each and one
mixed multiset with two orderings. The resulting fourth moment is
$(1^2+1^2+2^2)^2=36$. This agrees with the bound $4\cdot4^2=64$ in
\eqref{eq:moment}, while a single factorial would give only $32$.
\end{example}

\section{Lists on a graph}
\begin{proof}[Proof of Corollary~\ref{cor:graph}]
Fix the labels and all lists before choosing the potentials.
Independently select $t_x$ uniformly from $D_x$ at every vertex.
For a directed edge $e=(x,y)$ the event of equal potentials has
probability $|D_x\cap D_y|/(|D_x||D_y|)\le2/q$.
The probability of an insufficient representation count is at most
$Z_{N_e}/(|D_x||D_y|)$. Thus the combined failure probability is
at most $p=2/q+4\sup_N Z_N/q^2$.
The event depends on just two variables and is independent of the
sigma-algebra generated by all events on disjoint edges.
There are at most $2\Delta$ other events meeting its endpoints,
including any parallel or reverse edges. By \eqref{eq:target},
$\exp(1)(2\Delta+1)p=o(1)$.
The symmetric Lov\'asz local lemma \cite{LLL} gives a simultaneous
choice. An edgeless graph needs no such argument.

For clarity, take $b=2\Delta$ and $z=1/(b+1)$ when there is an
edge. For large $k$ one has $p\le z(1-z)^b$. Induct on the size
of a set of other events conditioned to be absent to bound the
conditional failure probability by $z$. Conditioning first on the
absence of nonneighbors leaves the event probability unchanged.
The extra denominator for avoiding its at most $b$ neighbors is at
least $(1-z)^b$ by the chain rule and the induction hypothesis.
The same induction ensures positive conditioning probabilities.
Multiplying the successive avoidance probabilities finishes the argument.
\end{proof}

\begin{remark}
For lists of size at least $\eta q$ with $0<\eta\le1$, the same proof
uses $p_\eta=1/(\eta q)+\sup_N Z_N/(\eta^2q^2)$. In particular,
fixed positive $\eta$ permits $\Delta=o(L^{12/5}\ell^2)$.
This is an immediate parameter consequence.
\end{remark}

\begin{example}
On a directed triangle $x\to y\to z\to x$ one obtains shifts
$2(t_x-t_y),2(t_y-t_z),2(t_z-t_x)$. Their sum is zero, including when
all three labels coincide. Each shift can be nonzero. The diagonal
$u=v$ in the table has mass $1/q$, already covered by the permitted
error. Hence the bound does not decide $r(N)$ at any specified $N$.
\end{example}

\section{Limitations and open problems}
The threshold scale $X_0$ in the main theorem is ineffective owing
to the use of Siegel's theorem in the conductor range of the zero-free
and density estimates. Moreover, the simultaneous graph-shift
conclusion guarantees representation counts only after applying
vertex-potential shifts drawn from the fixed Bose--Chowla table,
and does not imply a prime-pair representation at an unshifted
target integer. Making the threshold scale effective, improving the
bad-pair decay exponent beyond $12/5$, or reducing the table size
below $(\log X)^{10}$ remain open.

\section*{Formal verification}
\begingroup\sloppy
The main table-uniformity and simultaneous graph-shift theorems of this
article have been formalized in Lean~4.36.0 (commit
\texttt{611c117bfaf7}, Mathlib
\texttt{fc4f59e577fe}) across 12~project
modules (\texttt{3{,}280} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries
\nolinkurl{Nine.S150Arcs.table_uniform}
(\nolinkurl{Nine/S150ArcsUniform.lean}), \nolinkurl{Nine.S150Arcs.graph}, and
\nolinkurl{Nine.S150Arcs.exists_uniform_table}
(\nolinkurl{Nine/S150Arcs.lean}) have been independently replayed with
\nolinkurl{LeanChecker.replayFromImports} and depend only on the standard
axioms \texttt{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. In the Lean development, the analytic arc
estimates import the bundled Lean~4.36.0 Dirichlet GRH progression
formalization (\nolinkurl{vendor/grh/src}, documented with full upstream
attribution in \nolinkurl{vendor/README.md}); no extra axioms are
introduced. Kernel checking certifies the formalized proof terms
relative to the stated Lean definitions and bundled libraries, and does
not replace independent mathematical peer review.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. The core proof on two-ended bad-pair bounds over a
fixed Bose--Chowla difference table and simultaneous vertex shifts on
bounded-degree directed graphs grew out of a platform submission
documented in the accompanying provenance archive, with independent
platform review of the cited analytic inputs. The canonical
Bose--Chowla table convention and the one-ended density problem build on
the preceding manuscript \cite{OneShift}. OpenAI Codex helped us
organize the source material and draft and revise the manuscript. The companion Lean~4.36.0 formalization builds on Mathlib and on the bundled upstream Dirichlet GRH progression formalization credited in \texttt{lean/vendor/README.md}.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape Independent Researcher (all authors)\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Changlong Du &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Zhe Lu &
\href{mailto:buyixianlz@gmail.com}{\nolinkurl{buyixianlz@gmail.com}} &
\href{https://orcid.org/0009-0008-5191-4140}{\nolinkurl{https://orcid.org/0009-0008-5191-4140}}\\
Yu Peng &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}

\end{document}